\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[capitalize,noabbrev]{cleveref}
\hypersetup{pdftitle={Strict locality of quantum Markov noise: thermal obstructions and positive repairs},pdfauthor={Mark Gladden},pdfsubject={Quantum Markov noise, strict locality and thermal reversibility}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\HS}{\mathrm{n}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cD}{\mathcal D}
\newcommand{\cK}{\mathcal K}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cV}{\mathcal V}
\newcommand{\Ch}{\operatorname{Ch}_{\!n}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\title{Strict locality of quantum Markov noise:\\thermal obstructions and positive repairs}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{5 November 2026}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
Local coefficients of a quantum Markov generator need not admit a positive decomposition into individually local noise operators. We relate this distinction to thermal reversibility and quantify the noise required to restore such a decomposition. For open transverse-field Ising chains with uniformly positive, bounded fields and couplings, every nonzero dissipator with individually range-$r$ jumps has a positive Kubo--Martin--Schwinger reversal defect when $N\geq5r-3$. At fixed inverse temperature and coupling bounds, the optimal defect divided by total canonical noise strength is $\exp[-\Theta(r\log r)]$; the upper construction allows nonlocal coherent control and need not preserve the Gibbs state. Coefficient locality and positive window decomposability coincide on an open chain by classical chordal decomposition. On a ring, the worst relative trace cost of a positive same-window repair is $[\pi^2/4+o(1)](r-1)^2/N^2$ for $r/N\to0$. This implies a necessary coefficient range of order at least $\log N/\log\log N$ for exactly reversible Ising generators. For a classical signed-cycle covariance, we determine the complete window-length repair curve and the local form of every trace optimum. Its trace cost is $\eps/\ell$ through half the ring and then vanishes, whereas the normalized dissipator diamond norm of every trace optimum remains of order $\eps$ in the positive-cost regime. Positive repair restores local factorization, not thermal reversibility.
\end{abstract}
}]
\section{Introduction}
A local thermal reservoir suggests noise operators supported in small physical regions. For an interacting quantum system, however, three notions must be separated: local coefficients of the generator, a positive decomposition into individually local jumps, and exact reversibility with respect to a Gibbs state. This paper asks when the first two notions coincide and how their difference constrains the third. Complete positivity is a global matrix condition; a local jump representation is a more restrictive positive-decomposition condition.

The argument has three parts. First, a projected Choi matrix turns thermal reversal outside the local-operator space into a sum of squares. For positive transverse-Ising chains this leakage is uniformly nonzero, giving an all-range obstruction even with arbitrary coherent control. Second, we compare the coefficient-local and physical-window positive cones. They coincide on an open chain but differ on a ring; a sharp positive-repair bound transfers the leakage obstruction to coefficient-local periodic generators. Third, a signed-cycle example resolves the cost as the permitted window grows and shows that a small covariance-trace cost need not mean a comparably small dissipator norm. Throughout, \emph{repair} means restoring positive local factorization, not restoring detailed balance.

\paragraph{Thermal context.}
Johnson, Ticozzi, and Viola developed a general framework for quasi-local frustration-free stabilization \cite{Johnson2016}. Their transverse-Ising examples in Section~5.4.2 exhibit growing neighborhoods at small sizes and anticipate an extensive requirement. Our hypothesis is different: global Kubo--Martin--Schwinger (KMS) symmetry, without requiring each local dissipative term to fix the target. We prove a physical-spin obstruction for every range and arbitrary spatially varying positive couplings. Local-conservation constraints provide another route to restrictions on thermal Lindblad descriptions \cite{Tupkary2023}; those constraints also restrict the bath-supported Lamb shift, whereas our coherent term is unrestricted.

Fagnola and Umanit\`a characterize the KMS noise space and drift \cite{Fagnola2010}; Ding, Li, and Lin use that structure to construct Gibbs samplers \cite{Ding2025}. Exact Gibbs sampling with controlled tails \cite{Chen2025,ChenNature2025}, fast mixing in spin chains \cite{Bergamaschi2026}, and microscopic KMS master equations with quasi-local jumps \cite{Scandi2026} are compatible with our obstruction. They do not require exact compact support. The same distinction matters for the quadratic-system construction of Shiraishi, Nakagawa, and Mori \cite{Shiraishi2026}. Thus our result is not an impossibility theorem for physical thermalization or efficient Gibbs sampling. Complex-time locality, originating with Araki \cite{Araki1969} and developed quantitatively by P\'erez-Garc\'ia and P\'erez-Hern\'andez \cite{Perez2023}, explains why compact-support approximations can nevertheless have very small reversal error.

The thermal proof uses global positivity rather than termwise detailed balance. Choi compression removes coherent and anticommutator terms, leaving a negative sum of squared reversed-jump tails, so different jumps cannot cancel. The model-specific step is to show that every nonzero local spin operator has such a tail. Total positivity of Jacobi evolution \cite{Schwarz1970} and Young-lattice path counting \cite{Stanley1988} give a uniform cofactor estimate even for odd spin operators with long Jordan--Wigner prefixes. An endpoint construction gives the matching $r\log r$ logarithmic order for the best normalized defect, without an exact-stationarity or mixing constraint on the approximants.

\paragraph{Positive-decomposition context.}
The distinction between local coefficients and positive local pieces is explicit in work on learning local Lindbladians \cite{Mobus2026}. Here support must fit in a contiguous physical window, not merely have bounded cardinality. The open-chain result is an application of classical chordal positive-semidefinite decomposition \cite{Agler1988,Vandenberghe2015}. The signed-cycle obstruction itself is also classical: it appears explicitly in Section~9.2 of Ref.~\cite{Vandenberghe2015}. We use this family to study a different optimization problem, allowing positive corrections but requiring both the correction and the corrected covariance to decompose on actual physical windows.

Related cycle constants occur in cone inclusion \cite{Naevdal1998} and partial-matrix completion \cite{Blekherman2021}. Their completion constraints and normalizations differ from ours. Fourier and chordal-cover techniques for sparse sum-of-squares certificates \cite{Fawzi2016,Fawzi2017} are likewise antecedents, not new tools claimed here. The contributions are the physical-window repair bounds and their thermal transfer, together with the exact variable-window cost, full-cone optimizer rigidity, and operational-norm comparison. Pairwise compatibility alone is insufficient on a ring: a clique need not fit inside a single permitted window.

Table~\ref{tab:scope} summarizes the questions and their boundaries. Section~\ref{sec:framework} defines the common framework; Sections~\ref{sec:thermal}--\ref{sec:window} develop the three parts above. The appendices give analytic proofs and a qualified interacting extension. Formal and computational evidence is described separately in Section~\ref{sec:formal} and Appendix~\ref{app:evidence}.

\begin{table*}[t]
\caption{Result map: locality, reversal, and positive repair. $R$ is always total canonical covariance trace. Coherent control is unrestricted in the thermal bounds. The repair statements concern covariances and do not assume a Gibbs state.}\label{tab:scope}
\small\centering
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Question & Main hypotheses & Conclusion and boundary \\
\midrule
Individual-jump reversal (Theorem~\ref{thm:ising}) & Open positive Ising chain; $\beta>0$; $N\ge5r-3$ & $d_\rho/R\ge(B_r^{\rm cof})^2$; exact nonzero noise needs at least one extensive jump. Not a stationarity-only theorem.\\
Best defect (Theorem~\ref{thm:matched}) & Same lower-bound family; unrestricted coherent term & $E_r=\exp[-\Theta(r\log r)]$; unchanged primitive infimum. Approximants need not be Gibbs stationary; no gap guarantee.\\
Same-window repair (Theorem~\ref{thm:repair}) & Ring; $C\succeq0$ coefficient-local; positive $B$ and $C+B$ window-decomposable & Exact range-two cost and sharp $[\pi^2/4+o(1)](r-1)^2/N^2$ worst trace cost.\\
Coefficient-local reversal (Corollary~\ref{thm:ringthermal}) & Periodic positive Ising family; $R>0$; zero reversal defect & Necessary range coefficient $1/6$ in \eqref{eq:sixth}; no claimed linear ring bound.\\
Variable-window family (Section~\ref{sec:window}) & Signed-cycle $C_a$; full physical correction cone & Trace cost $\eps/\ell$ through half the ring, then zero; trace-optimal diamond cost remains order $\eps$.\\
\bottomrule
\end{tabularx}
\end{table*}

\section{Noise, locality, and thermal reversal}\label{sec:framework}
Let $\mathcal H=\bigotimes_{j=1}^N\mathcal H_j$, $d=\dim\mathcal H$, and $\tau(A)=\Tr(A)/d$. Unless stated otherwise the sites are qubits. Unsubscripted operator norms are spectral norms; $\|\cdot\|_1$ is the trace norm. We use $\dagger$ for operator adjoints and $*$ for conjugate transpose on coefficient matrices. We use the Schr\"odinger convention
\begin{equation}\label{eq:gksl}
\cL(A)=-i[G,A]+\sum_\alpha\left(L_\alpha A L_\alpha^\dagger-\tfrac12\{L_\alpha^\dagger L_\alpha,A\}\right),
\end{equation}
with $G=G^\dagger$. A jump has range at most $r$ when it is supported in a single interval of at most $r$ sites, with cyclic intervals used on a ring. Range counts sites, not bonds. A sum of operators in different windows is not thereby an individually local jump: for example, $X_1+X_N$ belongs to the span of one-site operators but is not supported on one site.

Remove scalar parts of the jumps into the coherent term. In a normalized Hilbert--Schmidt orthonormal, traceless tensor-product basis $\{P\}$, write $L_\alpha=\sum_P v_{\alpha P}P$. The canonical covariance and total noise strength are
\begin{equation}\label{eq:covariance}
 C=\sum_\alpha v_\alpha v_\alpha^*,\qquad
 R=\Tr C=\sum_\alpha\norm{L_\alpha-\tau(L_\alpha)I}_{2,\HS}^2,
\end{equation}
where $\norm{A}_{2,\HS}^2=\tau(A^\dagger A)$. These quantities do not depend on the scalar-free factorization. $R$ is the total canonical strength, not a count restricted to population-changing or otherwise ``active'' noise. Dividing a defect by $R$ removes the trivial improvement obtained by slowing down all noise rates.

For a faithful Gibbs state $\rho=e^{-\beta H}/\Tr(e^{-\beta H})$, define
\begin{align}
 \Gamma_\rho(A)&=\rho^{1/2}A\rho^{1/2},&
 \cL^\sharp&=\Gamma_\rho\cL^\dagger\Gamma_\rho^{-1},\label{eq:reverse}\\
 \Theta_\beta(A)&=e^{-\beta H/2}Ae^{\beta H/2},&
 J_\rho(A)&=\Theta_\beta(A^\dagger).\label{eq:J}
\end{align}
Here $\cL^\dagger$ is the Hilbert--Schmidt adjoint and $J_\rho$ is antilinear. Define the optimized reversal defect
\begin{equation}\label{eq:defect}
 d_\rho(\cL)=\inf_{K=K^\dagger}\norm{\cL-\cL^\sharp+i[K,\cdot]}_\diamond.
\end{equation}
The diamond norm is the completely bounded trace norm of a linear map. The reverse need not be trace preserving. This is a generator defect, not a state distance, a mixing rate, or a finite-time channel error.

\paragraph{Zero defect still implies stationarity.}
Exact KMS symmetry means $\cL=\cL^\sharp$. More generally, suppose $\mathcal T_K=\cL-\cL^\sharp+i[K,\cdot]=0$. Trace annihilation gives $\cL^\dagger(I)=0$, and taking the adjoint yields
\[
 0=\mathcal T_K^\dagger(I)=-\Gamma_\rho^{-1}\bigl(\cL(\rho)\bigr).
\]
Thus $\cL(\rho)=0$. Since $\cL^\sharp(\rho)=0$, evaluating the compensated equality at $\rho$ also gives $[K,\rho]=0$. In finite dimensions the space of coherent derivations is closed, so zero defect in~\eqref{eq:defect} admits such an exact compensator. Zero defect is broader than strict KMS symmetry only by a compatible coherent motion; it does not evade Gibbs stationarity. Positive-defect approximations need not be exactly stationary and do not by themselves supply a mixing-rate or stationary-state-distance bound.

Let $\cV_r$ be the linear span of all interval-$r$ operators, including $I$, and let $Q_r$ project onto its orthogonal complement in normalized Hilbert--Schmidt space. For $\cA_X^0$, the traceless operators supported in $X$, put
\begin{equation}\label{eq:delta}
 \delta_r(H,\beta)=\min_{|X|\le r}\ \inf_{\substack{A\in\cA_X^0\\\norm A_{2,\HS}=1}}
                   \norm{Q_r\Theta_\beta(A)}_{2,\HS}.
\end{equation}
It suffices to minimize over full length-$r$ windows when $N\ge r$.

\begin{proposition}[Positive leakage obstruction]\label{thm:choi}
For every generator with individually range-$r$ jumps,
\begin{equation}\label{eq:choi-bound}
 d_\rho(\cL)\ge \delta_r(H,\beta)^2 R.
\end{equation}
The coherent term $G$, jump multiplicities, and jump rates are unrestricted.
\end{proposition}
\begin{proof}
Use $\ket\Omega=d^{-1/2}\sum_j\ket{jj}$, $\ket A_{\HS}=(A\otimes I)\ket\Omega$, and the normalized Choi matrix $\Ch(\mathcal T)=(\mathcal T\otimes\id)(\ket\Omega\bra\Omega)$. On the doubled space, $Q_r$ denotes the original projector transported by the unitary vectorization $A\mapsto\ket A_{\HS}$. Each Choi term of $A\mapsto XA+AY$ has $\ket I_{\HS}$ as its ket or bra, so double compression by $Q_r$ kills it. Forward jump terms also vanish under that compression. Reversed jump terms are $A\mapsto J_\rho(L_\alpha)A J_\rho(L_\alpha)^\dagger$. Hence, with $\mathcal T_K=\cL-\cL^\sharp+i[K,\cdot]$, for every $K$,
\begin{equation}\label{eq:negative-choi}
 Q_r\Ch(\mathcal T_K)Q_r
 =-\sum_\alpha\ket{Q_rJ_\rho(L_\alpha)}_{\HS}\bra{Q_rJ_\rho(L_\alpha)}_{\HS}.
\end{equation}
The trace norm is the sum of the squared norms on the right. Compression is trace-norm contractive, and the normalized Choi test is allowed in the diamond norm. Scalar parts disappear; adjunction preserves each local traceless unit sphere. Equation~\eqref{eq:delta} now gives \eqref{eq:choi-bound}.
\end{proof}
This proof uses global positivity, not termwise reversibility. It is consistent with the unitary freedom in the KMS noise-space characterizations of Refs.~\cite{Fagnola2010,Ding2025}; it does not assume that a given local jump is individually self-dual.

\section{A thermal obstruction at every jump range}\label{sec:thermal}
Consider the open transverse-field Ising chain
\begin{equation}\label{eq:ising}
 \begin{gathered}
 H_N=-\sum_{j=1}^N h_jZ_j-\sum_{j=1}^{N-1}J_jX_jX_{j+1},\\
 0<a_-\le h_j,J_j\le a_+.
 \end{gathered}
\end{equation}
Fix $\beta>0$. Translation invariance is not assumed. The positive lower bound on both fields and couplings excludes disconnected chains and zero-field degeneracies.

Theorem~\ref{thm:ising} uses two explicit positive certificates, $B_r^{\rm cof}$ and $B_r$. Their complete formulas are given in \eqref{eq:cof-parameters}--\eqref{eq:Bsimple}; the simpler $B_r$ makes the range dependence transparent.

\begin{theorem}[All-range physical-spin leakage]\label{thm:ising}
For \eqref{eq:ising}, if $N\ge5r-3$, then
\begin{equation}\label{eq:ising-leak}
 \delta_r(H_N,\beta)\ge B_r^{\rm cof}\ge B_r>0,
 \qquad -\log B_r=6r\log r+O(r).
\end{equation}
The constants in $O(r)$ depend only on $\beta,a_-,a_+$, not on $N$, the window position, or the coupling pattern. Consequently, every exactly KMS-symmetric generator with nonzero canonical noise has, in every jump representation, at least one jump whose range exceeds $\lfloor(N+3)/5\rfloor$.
\end{theorem}
The statement is about the existence of a long jump in any representation, not about every jump being long. It applies to the broader zero-defect condition \eqref{eq:defect}. It does not exclude stationary but nonreversible local generators.

The main issue in the proof is physical support. A local odd spin operator contains a Jordan--Wigner parity prefix, so locality cannot be read directly from the support of a single fermionic mode. Appendix~\ref{app:spin} treats both parity sectors. It selects forbidden physical-spin output strings, expresses their coefficient matrices through minors of a positive Jacobi semigroup, and bounds the inverse cross block by ratios of cofactors. The prefix determinants cancel in the ratios before estimation. This is what makes the estimate uniform in the location of the input interval.

\subsection{The attainable defect scale}
For a fixed finite $H_N$, define
\begin{equation}\label{eq:E}
 E_r(H_N,\beta)=\inf_{\substack{\cL\text{ with individual range-}r\text{ jumps}\\R>0}}
                         \frac{d_\rho(\cL)}R.
\end{equation}
No Gibbs-stationarity, coherent-locality, or mixing assumption is imposed in this infimum.

\begin{theorem}[Matched logarithmic order]\label{thm:matched}
For an open nearest-neighbor Hamiltonian with each on-site and bond term of operator norm at most $J$, put
\begin{equation}\label{eq:upper-constants}
 z=3\beta J,\quad w=e^z-1,\quad F=e^{z+w},\qquad
 U_r=4F^2\frac{w^r}{r!}.
\end{equation}
For $N\ge r$, $E_r(H_N,\beta)\le U_r$. In the Ising family \eqref{eq:ising}, $N\ge5r-3$, one therefore has
\begin{equation}\label{eq:matched}
 (B_r^{\rm cof})^2\le E_r(H_N,\beta)\le U_r,
 \qquad -\log E_r=\Theta(r\log r).
\end{equation}
The infimum is unchanged by restricting to primitive generators, meaning generators with a unique faithful stationary state and convergence to it.
\end{theorem}
The asymptotic statement is uniform along sequences $r\to\infty$ with $N=N(r)\ge5r-3$, at fixed $\beta,a_-,a_+$. It is not a limit in $r$ at fixed $N$. Here $J=a_+$ may be used for \eqref{eq:ising}. The lower and upper estimates give respectively $12r\log r+O(r)$ and $r\log r+O(r)$ in the exponent; they do not identify its leading constant. Equivalently, the required range for small normalized defect has order $\log(1/\eps)/\log\log(1/\eps)$ within this optimization problem and the same size regime, with conservative necessary coefficient $1/12$ and achievable coefficient $1$.

For the upper construction, choose an endpoint Pauli $P$ and truncate the Hamiltonian to $X=[1,r]$. The single jump
\begin{equation}\label{eq:truncatedjump}
 L_X=e^{-\beta H_X/4}P e^{\beta H_X/4}
\end{equation}
is exactly supported in $X$. A suitable, generally nonlocal coherent term makes the drift thermally self-dual. The defect is then the difference of two one-Kraus completely positive maps. Reaching the omitted boundary bond requires at least $r$ support-growth steps in the complex-time expansion, yielding \eqref{eq:upper-constants}. Adding arbitrarily weak on-site Pauli noise makes the generator primitive without changing the infimum. Appendix~\ref{app:growth} gives both constructions. Neither establishes that the primitive stationary state is the desired Gibbs state, or that its relaxation time remains bounded as the added noise vanishes.

\subsection{Stability and generic interacting chains}
The same finite forbidden output rows can be used for bounded interacting perturbations of \eqref{eq:ising}. For each fixed $r$ and $\beta$, the leakage floor survives an explicit sufficiently small perturbation of every local term, uniformly in system size and without translation invariance. On large rings it survives after a distant-cut error is included. The permitted perturbation size depends on $r$.

There is also an analytic genericity statement: at fixed $\beta>0$, a full-measure residual subset of the twelve real translation-invariant one- and two-site coupling parameters has a positive leakage floor at every fixed range, for all sufficiently large rings. These are range-by-range assertions, not a common range-independent perturbation ball. Appendix~\ref{app:interacting} states the certificates and explains why they do not settle a prescribed nongeneric interacting point at all ranges and temperatures.

\section{From local coefficients to local jumps}\label{sec:cones}
Let $E_X$ embed the traceless operator coordinates of a physical window $X$ into the global coordinate space. Let $\mathsf E_{N,r}$ contain exactly those coordinate pairs $(P,Q)$ for which $\supp P\cup\supp Q$ fits in one range-$r$ window. Define
\begin{align}
 \cK_{N,r}&=\left\{\sum_X E_X C_XE_X^*: C_X\succeq0\right\},\label{eq:Kcone}\\
 \cP_{N,r}&=\left\{C\succeq0:C_{PQ}=0\text{ for }(P,Q)\notin\mathsf E_{N,r}\right\}.\label{eq:Pcone}
\end{align}
Membership in $\cK_{N,r}$ is equivalent to having a representation with individually local jumps. Membership in $\cP_{N,r}$ will be called \emph{coefficient locality}. This is stronger than merely requiring every noise vector to lie in the linear span of local operators.

Modulo an arbitrary coherent term, coefficient locality is also equivalent to being a sum of window-supported linear superoperators, without requiring the summands to be completely positive generators. Indeed, double Choi compression off the identity extracts $C$. Conversely, each allowed pair of coordinates can be assigned to a containing window. The resulting local summands need not have positive covariances. This is the distinction relevant to locally specified, globally completely positive dynamics \cite{Mobus2026}.

\begin{proposition}[Open-chain physical cone]\label{thm:opencone}
On an open chain, $\cK_{N,r}=\cP_{N,r}$. Every covariance in this cone admits a local rank-one decomposition with exactly $\rank C$ nonzero terms. For qubits the real dimension of its linear span is
\begin{equation}\label{eq:conedim}
 (N-r+1)(4^r-1)^2-(N-r)(4^{r-1}-1)^2.
\end{equation}
\end{proposition}
\begin{proof}
Coordinates not contained in any permitted window have zero diagonal and hence zero row in a positive covariance; discard them. For each remaining basis word $P$, the starts of length-$r$ windows containing its support form an integer interval $J(P)$. Allowed pairs correspond exactly to intersecting intervals. The support graph is therefore an interval graph; the interval Helly property places every clique inside one actual window. Classical chordal sparse-PSD decomposition applies \cite{Agler1988,Vandenberghe2015}. For completeness, eliminate a vertex with clique neighbors. If its diagonal entry vanishes, positivity forces its row to vanish. Otherwise subtract its column outer product divided by that diagonal. The residual is positive by the Schur complement and has no new forbidden entries. Each nonzero subtraction lowers rank by one. This works for complex, singular matrices. Finally, each new physical window overlaps the preceding coordinate spaces in its length-$(r-1)$ overlap, giving \eqref{eq:conedim}.
\end{proof}
This is an application of a classical decomposition theorem, not a new chordality result. Signed patch labels are redundant on overlaps; they are not injective coordinates. No signed decomposition is being substituted for a positive one. In particular, Theorem~\ref{thm:ising} also applies to coefficient-local noise on an open chain: the cone equality supplies an individually local representation. The ring requires a quantitative replacement for this exact equality.

On a ring, pairwise compatibility does not ensure a common window. For example, at $N=9,r=4$, the one-site coordinates at sites $0,3,6$ are pairwise compatible but do not all lie in a single window. Their all-ones rank-one covariance lies in $\cP_{9,4}$, not in $\cK_{9,4}$: every positive summand of a rank-one matrix has the same range, which here is not a permitted window direction. See Figure~\ref{fig:geometry}.

\begin{figure}[t]
\centering% Scientific schematic; sites, pair arcs and labels are editable.
\begin{tikzpicture}[x=0.86cm,y=0.86cm,font=\small]
\draw[gray] (0,0) circle (1.10);
\foreach \j in {0,...,8}{
 \pgfmathsetmacro{\ang}{90-40*\j}
 \fill (\ang:1.10) circle (1.4pt);
 \node at (\ang:1.34) {\j};
}
\foreach \j in {0,3,6}{
 \pgfmathsetmacro{\ang}{90-40*\j}
 \draw[thick,fill=white] (\ang:1.10) circle (3.6pt);
 \fill (\ang:1.10) circle (1.3pt);
}
\draw[thick,->] (90:1.62) arc (90:-30:1.62);
\draw[thick,->] (-30:1.62) arc (-30:-150:1.62);
\draw[thick,->] (-150:1.62) arc (-150:-270:1.62);
\node[align=center] at (0,0) {$N=9$\\$r=4$};
\node[align=center,font=\footnotesize] at (0,-2.02)
 {Each pair fits; the triple does not.};
\end{tikzpicture}
\caption{Pairwise compatibility is not a common physical window. On a nine-site ring, each highlighted pair of sites $0,3,6$ fits in four consecutive sites (the three outer arcs). No length-four window contains all three. Their all-ones rank-one covariance is coefficient-local but has no positive range-four window decomposition. The obstruction is physical support, not failure of positivity.}\label{fig:geometry}
\end{figure}

\subsection{Sharp same-window positive repair}
On a ring define
\begin{equation}\label{eq:h}
 h_{N,r}=\sup_{\substack{C\in\cP_{N,r}\\\Tr C=1}}
      \inf_{\substack{B\in\cK_{N,r}\\C+B\in\cK_{N,r}}}\Tr B.
\end{equation}
Both the correction and the corrected covariance must be positive sums on the same range-$r$ windows. The objective is total canonical trace. Local site dimensions may differ; the lower bounds assume every site has at least one nonidentity coordinate.

\begin{theorem}[Positive repair on a ring]\label{thm:repair}
For $N\ge5$,
\begin{equation}\label{eq:r2cost}
 h_{N,2}=\frac{\sec(\pi/N)-1}{2}.
\end{equation}
For integers $r\ge2$ with $r/N\to0$,
\begin{equation}\label{eq:asympcost}
 h_{N,r}=\left[\frac{\pi^2}{4}+o(1)\right]\frac{(r-1)^2}{N^2}.
\end{equation}
The relative error can be bounded by $O(r/N)$ uniformly in the local dimensions. The result includes complex, singular, spatially nonuniform covariances. Also $h_{N,1}=0$.
\end{theorem}
A finite bound useful without taking a limit is $h_{N,r}\le13(r-1)^2/N^2$ for $N\ge8r$. Appendix~\ref{app:repair} supplies a sharper computable bound and proves \eqref{eq:asympcost}. There is no assertion of an exact finite-$N$ formula for every $r$.

For range two, eliminating exact-bond coordinates leaves a block-cycle covariance $S=D+O$, plus already local positive pieces. Sine-weighted cuts and cut-dependent alternating signs give $D\pm cO\in\cK_{N,2}$, where $c=\cos(\pi/N)$. Adding
\begin{equation}\label{eq:r2repair}
 B=\frac{1-c}{2c}(D-cO)
\end{equation}
then makes the full covariance locally decomposable. This halves the worst cost of a correction restricted to on-site coordinates, whose value is $\sec(\pi/N)-1$. It is important to alternate relative to each opened path, not to assume a consistent alternating sign around an odd ring.

For general range, a Dirichlet sine filter first produces a positive window-decomposable covariance whose entries are multiplied by a scalar autocorrelation kernel. Inverting that kernel on the finite space of allowed anchor displacements gives a signed combination of its phase conjugates. The positive and negative parts are the desired corrected covariance and repair. Discrete $N$th-root phases preserve the ring seam. An embedded cycle on $\lceil N/(r-1)\rceil$ active sites supplies the matching lower bound for every large $N$, not just divisible sizes. These are physical-window versions of Fourier and positive-decomposition methods, with the antecedents described in Refs.~\cite{Blekherman2021,Fawzi2016,Fawzi2017}.

\subsection{Thermal consequences for coefficient locality}\label{subsec:transfer}
For any covariance $C=\sum_a v_av_a^*$, let $V_a$ be its associated noise operators and define
\begin{equation}\label{eq:tailfunctional}
 \mathcal T_r(C)=\sum_a\norm{Q_rJ_\rho(V_a)}_{2,\HS}^2.
\end{equation}
This functional is factorization independent and real-linear on Hermitian matrices. In coordinates the reversed covariance is $A\overline C A^*$, not $ACA^*$, because $J_\rho$ is antilinear. If $C\in\cP_{N,r}$, the forward Choi compression still vanishes, so $d_\rho(\cL)\ge\mathcal T_r(C)$.

\paragraph{Transfer principle.}
Suppose local noise satisfies $\mathcal T_r(B)\le\Lambda\Tr B$ for $B\in\cK_{N,r}$, and has leakage floor $\delta_r$. If $B,C+B\in\cK_{N,r}$ and $\Tr B\le\eta R$, then
\begin{equation}\label{eq:transfer}
 \frac{d_\rho(\cL)}R\ge
 \max\{0,\delta_r^2-(\Lambda-\delta_r^2)\eta\}.
\end{equation}
Indeed, $\mathcal T_r(C)+\mathcal T_r(B)\ge\delta_r^2(R+\Tr B)$, and $\Lambda\ge\delta_r^2$. No norm comparison of a nonlocal spectral jump with a local jump is needed.

For qubit nearest-neighbor Hamiltonians with local-term norm at most $a_+$, the complex-time estimate in Appendix~\ref{app:growth} permits
\begin{equation}\label{eq:Lambda}
 \Lambda\le 2^r e^{2zr+2w},\qquad z=2\beta a_+,\quad w=e^z-1.
\end{equation}
A distant cut transfers the Ising leakage estimate to a large periodic chain. Combining \eqref{eq:transfer}, \eqref{eq:asympcost}, and \eqref{eq:Lambda} gives the following consequence.

\begin{corollary}[Periodic coefficient-range obstruction]\label{thm:ringthermal}
Fix $\beta>0$ and $0<a_-\le a_+$. For periodic physical-spin transverse-Ising Hamiltonians with all fields and bonds in $[a_-,a_+]$, let $\cL_N$ have nonzero canonical noise, coefficient range $r_N$, and $d_{\rho_N}(\cL_N)=0$. Then
\begin{equation}\label{eq:sixth}
 \liminf_{N\to\infty}\frac{r_N\log\log N}{\log N}\ge\frac16.
\end{equation}
The coherent terms and spatial patterns of the noise are arbitrary.
\end{corollary}
To see the scale, for $r=O(\log N/\log\log N)$ the distant-cut error is smaller than $B_r/2$, so $\delta_r^2\ge\exp[-12r\log r-O(r)]$. The negative repair term is at most $\exp[O(r)]r^2/N^2$. The right side of \eqref{eq:transfer} is positive whenever $12r\log r+O(r)<2\log N$. Applying this argument on any subsequence violating \eqref{eq:sixth} proves the claim. This is a conservative necessary coefficient, not a linear periodic bound or an optimal range law.

\section{Exact window-length tradeoff and operational cost}\label{sec:window}
The worst-case repair theorem keeps the same window length before and after correction. A complementary question fixes a coefficient-local covariance and allows the repair windows to grow. The following family resolves that question exactly and shows why covariance trace is not an operational error norm.

The covariance seed is the classical signed-cycle example of Ref.~\cite[Section~9.2]{Vandenberghe2015}, up to a sign gauge and scaling. Specifically, setting $U=-V$ and $\lambda=1/a$ gives $C_a=a(\lambda I+U+U^*)$. What we determine here is its repair optimization in the full physical-window cone, not a new failure of chordal decomposition.

Take one normalized Hermitian on-site coordinate at each of $N\ge5$ sites. Let the real signed shift satisfy
\begin{equation}\label{eq:V}
 Ve_j=e_{j+1}\ (0\le j<N-1),\quad Ve_{N-1}=-e_0,\quad V^N=-I.
\end{equation}
On these selected coordinates put
\begin{equation}\label{eq:Ca}
 C_a=I-a(V+V^*),\quad \frac12<a\le\frac1{2\cos(\pi/N)},\quad \eps=2a-1.
\end{equation}
Extend $C_a$ by zero to every other physical operator coordinate. It is positive semidefinite and has trace $N$. It is positive definite on the selected subspace in the strict parameter interior, but not on the full coordinate space. At the upper endpoint its selected rank is $N-2$.

Let
\begin{equation}\label{eq:beta}
 b_{N,a}(\ell)=\frac1N\min_{\substack{B\in\cK_{N,\ell}\\C_a+B\in\cK_{N,\ell}}}\Tr B.
\end{equation}
The minimization permits all physical coordinates, complex factorizations, and nonuniform corrections; it is not restricted to a circulant ansatz.

\begin{theorem}[Exact variable-window cost]\label{thm:window}
For the family \eqref{eq:Ca},
\begin{equation}\label{eq:windowcost}
 b_{N,a}(\ell)=
 \begin{cases}
  \eps/\ell,&2\le\ell\le\lceil N/2\rceil,\\
  0,&\lceil N/2\rceil+1\le\ell\le N.
 \end{cases}
\end{equation}
For $\ell=1$ repair is infeasible. If instead $0\le a\le1/2$, $C_a$ already has a range-two positive decomposition.
\end{theorem}
The correction in \eqref{eq:windowcost} may increase the coefficient range of the corrected covariance beyond two. Thus this is not a nearest-neighbor-preserving repair theorem.

In the positive-cost regime, put $D_\ell(z)=\sum_{j=0}^{\ell-1}z^j$. An optimal correction is
\begin{equation}\label{eq:Bstar}
 B_* =\frac{\eps}{\ell^2}D_\ell(V)D_\ell(V)^*.
\end{equation}
Each column of $D_\ell(V)$ is a flat vector on an $\ell$-site physical window, with the seam sign required by \eqref{eq:V}. A dual witness is
\begin{equation}\label{eq:Well}
 W_\ell=\frac1\ell\sum_{d=-(\ell-1)}^{\ell-1}V^d,
\end{equation}
extended by \emph{zero} on unused coordinates. Every window compression is the rank-one projection onto its flat selected direction, with zero on auxiliary coordinates. Consequently $0\preceq W_{\ell,X}\preceq I_X$ and $\Tr(W_\ell C_a)=-N\eps/\ell$. These relations certify the lower bound for the full correction cone. An explicit positive Laurent identity certifies that $C_a+B_*$ is also window-decomposable. Once $\ell\ge\lceil N/2\rceil+1$, a fan triangulation of the cycle fits inside physical windows, and Schur elimination gives a decomposition of $C_a$ without correction. Appendix~\ref{app:window} proves these assertions.

For example, the rational choice $a=1/2+1/N^2$ lies strictly in the allowed selected-positive-definite interval and has $\eps=2/N^2$. At $N=9$, the costs for $\ell=2,3,4,5$ are respectively $1/81$, $2/243$, $1/162$, and $2/405$; for $\ell\ge6$ the cost is zero. The threshold is a geometric change in the permitted decomposition, not a thermodynamic phase transition.

\subsection{Rigidity of every trace optimum}
For each length-$\ell$ window $X$, let $v_X$ denote its seam-adjusted flat selected vector and $P_X=v_Xv_X^*/\ell$, zero on other coordinates. Pad smaller supports to such windows. If
\begin{equation}\label{eq:factBA}
 B=\sum_j b_jb_j^*,\qquad C_a+B=\sum_k a_ka_k^*
\end{equation}
are any local factorizations, then
\begin{equation}\label{eq:slack}
 \Tr B-\frac{N\eps}{\ell}
 =\sum_j\norm{(I-P_{X_j})b_j}^2+
   \sum_k\norm{P_{Y_k}a_k}^2.
\end{equation}
Thus every optimal correction column is flat on a full $\ell$-window and has no auxiliary-coordinate component; every corrected column has zero seam-adjusted mean on its assigned window. For a near-optimal correction, the trace excess controls the sum of the squared departures from these conditions.

Averaging any optimum under conjugation by $V$ gives \eqref{eq:Bstar}. It follows that $B_*$ is the unique $V$-invariant optimum, meaning $VB_*V^*=B_*$. This is invariance under the signed shift, not under the ordinary unsigned spatial shift. This is not a proof that every optimum is $V$-invariant or that arbitrary nonnegative flat-window weights of the correct total trace are feasible: the corrected covariance must still admit its own local positive decomposition.

\subsection{Trace savings do not give matching norm savings}
Specialize the selected coordinates to qubit Pauli operators $X_j$. For a real positive covariance $B$ on these coordinates, let $\cD_B$ be its canonical dissipator, with no added coherent term. The jumps may be chosen as commuting Hermitian operators $L_b=\sum_j b_jX_j$.

\begin{proposition}[Exact commuting-noise norm]\label{thm:normidentity}
For this dissipator,
\begin{equation}\label{eq:normidentity}
 \norm{\cD_B}_\diamond=2\max_{x\in\{\pm1\}^N}x^{\mathsf T}Bx.
\end{equation}
\end{proposition}
The upper bound follows from the completely positive map norm identity \cite{Watrous2018} and the anticommutator estimate. A superposition of the simultaneous $X_j$ eigenstates labeled by $x$ and $-x$ attains the lower bound without an ancilla; Appendix~\ref{app:window} gives the calculation.

The rigidity relation \eqref{eq:slack} makes every trace-optimal $B$ real in the gauge \eqref{eq:V}. Averaging sign configurations with one kink around the ring then gives, for \emph{every} such optimum,
\begin{equation}\label{eq:operational}
 2\eps\left[1-\frac{2(\ell^2-1)}{3N\ell}\right]
 \le\frac{\norm{\cD_B}_\diamond}{N}\le2\eps.
\end{equation}
The bracket is greater than $3/5$ throughout $2\le\ell\le\lceil N/2\rceil$. Hence the normalized trace cost $\eps/\ell$ coexists with normalized generator norm $\Theta(\eps)$, uniformly across that regime. This conclusion concerns all trace-optimal repairs, not a separate minimization of diamond norm over all repairs, and not a norm minimized over compensating Hamiltonians. It supplies no mixing-time or stationary-state-distance estimate.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figures/signed_cycle_tradeoff.pdf}
\caption{Trace and operational costs at $N=9$, $a=1/2+1/N^2$. Circles show the exact minimum trace cost; squares show the $V$-invariant optimum's dissipator norm, computed by exhaustive sign maximization in Proposition~\ref{thm:normidentity}. Vertical intervals give the analytic norm bounds for \emph{every} trace optimum. Only integer window lengths are defined. From $\ell=6$, zero correction is feasible.}\label{fig:tradeoff}
\end{figure}

\section{Discussion}
The thermal obstruction and the repair problem use the same positive structure in different ways. For individually local noise, the reversed Choi tail is a sum of squares and cannot cancel. For coefficient-local noise, that sum need not be a sum over individually local operators; positive repair supplies precisely the missing decomposition. The open chain and the ring differ because physical-window compatibility has different global geometry.

The all-range Ising theorem turns this structure into a system-size-independent leakage certificate. The upper construction bounds the reversal-defect infimum $E_r$ by a factorially decaying function of range. The matching result fixes the order of $-log E_r$. The admissible generators can use nonlocal coherent terms. Restricting to primitive generators preserves the infimum. They converge to their own faithful stationary states, with Gibbs stationarity and uniform mixing outside the optimization constraints.

The ring results separate three resources: coefficient range, positive jump range, and added total noise strength. Their sharp inverse-square same-window cost has a different meaning from the explicit family's inverse-window cost. Neither is an operational error bound without additional analysis. The signed-cycle calculation shows that trace-optimal corrections can exploit long flat windows without obtaining an equal improvement in their dissipator's diamond norm.

Several boundaries remain. The periodic coefficient-range lower bound $1/6$ is not claimed optimal. The exact coefficient in the thermal $r\log r$ exponent is not known here. Genericity and fixed-range perturbation theory do not establish the all-range, all-temperature assertion at a prescribed nongeneric interacting point. The full finite-$N$, arbitrary-range repair constant is not determined. None of these gaps is filled by the numerical or formal checks reported below. The archived research notes describe separate results on stationarity, finite-time entropy, and residual scaling.

\section{Evidence and reproducibility}\label{sec:formal}
The results are analytic theorems. Supplied Lean evidence verifies selected finite-dimensional interfaces, not the full thermal or repair arguments; Appendix~\ref{app:evidence} specifies the limits. Missing formalization is not a missing analytic proof.

The research package records finite diagnostic checks and source-manifest validation, alongside the original Lean replay logs. Checks cover selected Laurent identities, window witnesses, cofactor matrices, and sign maximizations. They do not replace the general proofs. Figure values follow stated formulas, not numerical cone optimization.

\paragraph{Contributions and disclosure.}
Mark Gladden directed the research at EQP AI. AI models contributed to derivations, code, criticism, and writing. The AI-assisted reviews were internal research checks. Appendix~\ref{app:evidence} preserves the fuller contribution account and exact limitations of the supplied formal evidence.

\section*{Acknowledgments and availability}
The author thanks the cited researchers and the Lean and mathlib contributors; citation implies neither participation nor endorsement. EQP AI provided research and computational support.

The accompanying research package contains editable sources, the independent assessment, the full cumulative archive, retained derivations and formal evidence, and reproducible diagnostic outputs. Its comparison-paper index identifies the consulted versions and their original URLs.

\clearpage\onecolumn\appendix
\section{Physical-spin leakage and the cofactor bound}\label{app:spin}
This appendix proves Theorem~\ref{thm:ising}. All norms on operator coordinates use the normalized Hilbert--Schmidt inner product. Ordered Majorana monomials, with harmless unit phases, form an orthonormal basis.

\subsection{Explicit certificates}
For an integer $r\ge1$, set
\begin{equation}\label{eq:cof-parameters}
 \begin{gathered}
 m=2r,\quad q=4r-2,\quad s=6r-3,\\
 A^{(r)}_{ij}=\frac1{(q+i-j)!}\quad(0\le i,j<m).
 \end{gathered}
\end{equation}
The matrix is invertible. For $x>0$, define
\begin{align}
 V_{m,q}(x)&=\max_{i,j}\abs{(A^{(r)})^{-1}_{ji}}x^{-(q+i-j)},\nonumber\\
 B_r^{\rm cof}&=\frac{e^{-2\beta a_+(m-1)-(5/2)(\beta a_+)^2}}{mV_{m,q}(\beta a_-)},\label{eq:Bcof}\\
 B_r&=\frac{(m-1)!\min\{1,(\beta a_-)^s\}\,e^{-2\beta a_+(m-1)-(5/2)(\beta a_+)^2}}
 {2m\,s!\,(2s)^{m-1}}.\label{eq:Bsimple}
\end{align}
These are explicit conservative certificates, not optimized constants.

\subsection{Jacobi evolution and the physical output rows}
Introduce the Jordan--Wigner Majoranas
\begin{equation}\label{eq:JW}
 c_{2j-1}=Z_1\cdots Z_{j-1}X_j,\qquad c_{2j}=Z_1\cdots Z_{j-1}Y_j.
\end{equation}
Then $H_N=i\sum_{s=1}^{2N-1}a_sc_sc_{s+1}$, with $a_{2j-1}=h_j$ and $a_{2j}=J_j$. In the phase gauge $b_s=i^sc_s$, the one-particle action of $\Theta_\beta$ is
\begin{equation}\label{eq:Jacobi}
 T=e^{\beta K},\qquad K_{s,s+1}=K_{s+1,s}=a_s,\quad K_{ss}=0.
\end{equation}
In particular, $\norm K\le2a_+$ and $e^{-2\beta a_+}I\preceq T\preceq e^{2\beta a_+}I$. On ordered products, the coefficients of the evolution are the corresponding minors of $T$. One can see this by taking exterior powers; the additive compounds of $K$ are the weighted nearest-neighbor exclusion matrices. Their off-diagonal entries are nonnegative, and the connected exclusion graphs make the relevant heat-kernel entries positive. This is the tridiagonal setting of classical total positivity \cite{Schwarz1970}.

Let the input interval be $X=[a,b]$, $b-a+1=r$, with Majorana block $B=[2a-1,2b]$ and prefix $C=[1,2a-2]$. Suppose first that at least $2r-1$ sites are available to its right. Choose $Y=[b+r,b+2r-1]$ and let $E$ be its Majorana block. Both $B$ and $E$ have $m=2r$ coordinates, and $E=B+q$ with $q=4r-2$.

An even local spin operator has basis monomials $b_S$ with $S\subset B$ and $|S|$ even. An odd local spin operator instead has basis monomials $b_Cb_S$ with $|S|$ odd. The prefix is essential. For each nonzero degree $k$, retain output rows with $k-1$ indices $U\subset B$ and one index $y\in E$, retaining the prefix $C$ in the odd case. Each selected monomial is a physical spin string whose containing interval has more than $r$ sites. For $k=1$ the odd prefix explicitly creates the intervening string; for higher degrees the selected rightmost index lies beyond the required physical span. Thus all selected rows lie in $\cV_r^\perp$. Different retained degrees and parities are orthogonal.

For matrices $F$ and $G$ on the input block, the coefficient map to these rows has the form
\begin{equation}\label{eq:cross-exterior}
 \mathcal C_k(F,G)=(\wedge^{k-1}F\otimes G)\Delta_k,\qquad
 \Delta_k^*\Delta_k=kI.
\end{equation}
For an ordered basis wedge, the convention is
\[
 \Delta_k(e_{s_1}\wedge\cdots\wedge e_{s_k})
 =\sum_{\nu=1}^k(-1)^{k-\nu}
 (e_{s_1}\wedge\cdots\widehat{e_{s_\nu}}\cdots\wedge e_{s_k})\otimes e_{s_\nu}.
\]
The hat denotes omission. Distinct output tensor coordinates are orthogonal, giving $\Delta_k^*\Delta_k=kI$. In the even sector $F=T[B,B]$ and $G=T[E,B]$. In the odd sector let $\widetilde S$ be the Schur complement of $T[C,C]$ in $T$, and put $F=\widetilde S[B,B]$, $G=\widetilde S[E,B]$; the whole map has the extra factor $d_C=\det T[C,C]$. Principal compression and the variational characterization of a positive Schur complement give $\sigma_{\min}(F)\ge e^{-2\beta a_+}$. Also $d_C\ge1$, as it is a diagonal entry of an exponential of a nonnegative exclusion adjacency matrix and includes its constant term. It remains to bound $\sigma_{\min}(G)$ independently of $|C|$.

\subsection{A weighted exclusion-path estimate}
We give the path-counting estimate explicitly because taking separate crude bounds on an extensive determinant and its cofactor would lose uniformity. For partitions $\lambda\subset\mu$, let
\begin{equation}
 h(\mu/\lambda)=\frac{f^{\mu/\lambda}}{(|\mu|-|\lambda|)!},
\end{equation}
where $f^{\mu/\lambda}$ counts standard skew tableaux, equivalently increasing paths in Young's lattice. Write $U$ for adding a box and $D$ for removing one. The classical differential-poset identity is $DU-UD=I$ \cite{Stanley1988}, whence coefficientwise normal ordering gives
\begin{equation}\label{eq:normal-order}
 e^{t(U+D)}=e^{t^2/2}e^{tU}e^{tD}.
\end{equation}
This identity is used as a power-series identity in nonnegative path counts; no unbounded-operator domain assertion is needed.

Suppose $\lambda$ has $p$ distinct positive row lengths. Divide its rows into $p$ rectangles of equal row length. Restricting a tableau of $\lambda/\nu$ to those rectangles and recording the interleaving of its labels gives, after summing over a superset of possible rectangular complements,
\begin{equation}\label{eq:tableaux-bound}
 \sum_{\substack{\nu\subset\lambda\\|\lambda|-|\nu|=u}}(f^{\lambda/\nu})^2\le p^u u!.
\end{equation}
Indeed, if $u_b$ boxes are removed from rectangle $b$, the number is bounded by $\binom{u}{u_1,\ldots,u_p}\prod_b f^{\alpha_b}$, where $\alpha_b$ is the rotated complement. Squaring, summing, and using $\sum_{|\alpha|=v}(f^\alpha)^2=v!$ yields \eqref{eq:tableaux-bound}. For $\nu\subseteq\lambda\subseteq\mu$, dropping comparisons between the two skew pieces gives
\begin{equation}
 h(\mu/\nu)\le h(\mu/\lambda)h(\lambda/\nu).
\end{equation}
Expanding \eqref{eq:normal-order} and applying these bounds therefore gives
\begin{equation}\label{eq:Young-bound}
 \bra\mu e^{t(U+D)}\ket\lambda
 \le h(\mu/\lambda)t^{|\mu|-|\lambda|}e^{(p+1/2)t^2}.
\end{equation}
For the empty partition $p=0$ and the same formula holds.

A sorted exclusion configuration $s_1<\cdots<s_k$ corresponds to $\lambda_i=s_{k+1-i}-(k+1-i)$. Suppose the final configuration $R$ is coordinatewise to the right of $S$, with total displacement $D_0$. The net rightward crossings $n_e$ of each edge are determined by the endpoints and are nonnegative. Every path of length $D_0+2v$ has weight
\begin{equation}
 W\prod_e a_e^{2b_e},\qquad W=\prod_e a_e^{n_e},\quad \sum_e b_e=v.
\end{equation}
All shortest increasing paths have exactly weight $W$. Bounding only the extra paired crossings by $a_+$ and using \eqref{eq:Young-bound} gives
\begin{equation}\label{eq:weighted-path}
 W\beta^{D_0}h(\mu/\lambda)
 \le\det T[R,S]
 \le W\beta^{D_0}h(\mu/\lambda)e^{(p+1/2)(\beta a_+)^2}.
\end{equation}
The exact $W$ is retained for cancellation.

\subsection{Cofactors, including the odd prefix}
For $G=T[E,B]$, moving all $m$ particles by $q$ takes $mq$ hops. Its shortest-path coefficient is
\begin{equation}\label{eq:det-A}
 \det A^{(r)}=\prod_{j=0}^{m-1}\frac{j!}{(q+j)!}>0.
\end{equation}
Delete output row $i$ and input column $j$. The remaining displacement is $mq-\ell_{ij}$, where $\ell_{ij}=q+i-j$. The initial cofactor partition has at most two distinct positive row lengths, regardless of the starting position of $B$. The quotient of the full shortest-path weight by the cofactor weight is exactly the weight of one path from input $j$ to output $i$:
\begin{equation}\label{eq:weight-cancel}
 \frac W{W_{ij}}=\prod_{e=b_0+j}^{b_0+q+i-1}a_e\ge a_-^{\ell_{ij}},
\end{equation}
where $b_0$ is the first Majorana index in $B$. Apply the upper estimate in \eqref{eq:weighted-path} to the cofactor and the lower estimate to the determinant. The inverse-cofactor formula yields
\begin{equation}\label{eq:inverse-G}
 \abs{(G^{-1})_{ji}}\le e^{(5/2)(\beta a_+)^2}
   \abs{(A^{(r)})^{-1}_{ji}}(\beta a_-)^{-\ell_{ij}}.
\end{equation}
Since $\norm M\le m\max_{ij}|M_{ij}|$, this bounds the smallest singular value of $G$ from below by $[m e^{(5/2)(\beta a_+)^2}V_{m,q}(\beta a_-)]^{-1}$.

For the odd sector, every Schur minor is
\begin{equation}\label{eq:Schurminor}
 \det \widetilde S[R,V]=\frac{\det T[C\cup R,C\cup V]}{d_C}.
\end{equation}
Thus $d_C$ cancels in each inverse-cofactor ratio before any estimate. The full initial configuration $C\cup B$ is a filled initial segment, corresponding to the empty partition. Deleting one input coordinate produces a single-column partition, so the cofactor now has at most one distinct positive row length. The same weight cancellation \eqref{eq:weight-cancel} holds. Equation~\eqref{eq:inverse-G}, with its conservative coefficient $5/2$, therefore remains valid; the external factor $d_C\ge1$ cannot weaken the bound. No volume-dependent norm of the parity prefix enters.

By \eqref{eq:cross-exterior}, each degree-$k$ selected map has smallest singular value at least
\begin{equation}
 \frac{\sqrt{k}\,e^{-2\beta a_+(k-1)-(5/2)(\beta a_+)^2}}
 {mV_{m,q}(\beta a_-)}\ge B_r^{\rm cof}.
\end{equation}
This proves the leakage bound when there is room to the right. If not, reflect the Jordan--Wigner order. Since $N-r\ge4r-3$ when $N\ge5r-3$, at least one side has $2r-1$ available sites. This covers every input window.

\subsection{An elementary explicit inverse estimate}
Write $A^{(r)}=\diag(1/(q+i)!)\,V$, where $V_{ij}=(q+i)_{\underline j}$ is a falling-factorial Vandermonde matrix. The $j$th falling-factorial coefficient of the Lagrange polynomial
\begin{equation}
 p_i(x)=\frac{\prod_{k\ne i}(x-q-k)}{\prod_{k\ne i}(i-k)}
\end{equation}
is $\Delta^j p_i(0)/j!$. With $s=q+m-1$ and $q\ge m$, direct estimation gives
\begin{equation}\label{eq:inverse-V}
 |(V^{-1})_{ji}|\le\frac{2^j}{j!}\frac{s^{m-1}}{i!(m-1-i)!}
 \le\frac{2(2s)^{m-1}}{(m-1)!}.
\end{equation}
Multiplication by $(q+i)!\le s!$ implies
\begin{equation}
 V_{m,q}(x)\le\frac{2s!(2s)^{m-1}}{(m-1)!}\max\{1,x^{-s}\}.
\end{equation}
This proves \eqref{eq:Bsimple}. Stirling's formula gives $-\log B_r=6r\log r+O(r)$. Combining with Proposition~\ref{thm:choi} proves the thermal conclusion. The upper complex-time tail of a one-site Pauli also gives $\delta_r\le e^{z+w}w^r/r!$, with $z=2\beta a_+$, $w=e^z-1$, so the leakage itself has the same $r\log r$ logarithmic order. This last observation alone would not bound the full diamond-norm defect; that requires the construction in the next appendix.

\begin{figure}[t]
\centering\includegraphics[width=0.78\textwidth]{figures/thermal_certificate.pdf}
\caption{The scaled logarithm of the conservative certificate in Eq.~\eqref{eq:Bsimple}, at $\beta a_-=\beta a_+=1/4$. Its slow approach to the asymptotic coefficient $6$ displays the finite-range corrections. The dashed line is an asymptote, not a separate bound. This plot does not show the optimal reversal defect or measured leakage; the certificate applies when $N\ge5r-3$.}\label{fig:thermalcertificate}
\end{figure}

\section{Complex-time support growth and an attainable defect}\label{app:growth}
\subsection{A volume-independent growth majorant}
Let each on-site and nearest-neighbor interaction have norm at most $J$, and let $A$ be supported in an interval of length $r$. In the nested-commutator expansion of $\alpha_t(A)=e^{tH}Ae^{-tH}$, track the monotone interval hull of all interactions used so far. A boundary interaction enlarges it by one site; an internal interaction does not. After $\ell$ growth events the hull has at most $r+\ell$ sites. Including the commutator factor two, total internal weight is bounded by $4J(r+\ell)$ and total boundary weight by $4J$. This argument also bounds complex coefficients in a local analytic perturbation.

After factoring $(4J)^k$, the resulting scalar recurrence is
\begin{equation}
 a_{k+1,\ell}=(r+\ell)a_{k,\ell}+a_{k,\ell-1},\qquad a_{0,0}=1.
\end{equation}
Its exponential generating functions are $f_\ell(z)=e^{rz}(e^z-1)^\ell/\ell!$. Consequently, for $z=4J|t|$ and $w=e^z-1$,
\begin{align}
 \norm{\alpha_t(A)}&\le \norm A\,\widehat F_r(t,J),&
 \widehat F_r(t,J)&=e^{rz+w},\label{eq:Fhat}\\
 \norm{\text{histories with at least }h+1\text{ growths}}
 &\le\norm A\,\widehat T_{r,h}(t,J),&
 \widehat T_{r,h}(t,J)&=e^{rz+w}\frac{w^{h+1}}{(h+1)!}.\label{eq:That}
\end{align}
The estimates are independent of chain length. On a ring, stopping hull growth after saturation only reduces the count. If two Hamiltonians agree on an $h$-site padding of the input, every differing history has at least $h+1$ growths, and their difference is bounded by twice \eqref{eq:That}. Passing from local normalized Hilbert--Schmidt inputs to operator norm costs at most $2^{r/2}$ on qubits. These elementary bounds are deliberately conservative; they serve the same locality purpose as the more developed complex-time estimates in Refs.~\cite{Perez2023,Bergamaschi2026}.

\subsection{A range-\texorpdfstring{$r$}{r} jump with self-dual drift}
Choose an endpoint Pauli $P$ with $P^2=I$ and $\tau(P)=0$, put $u=\beta/4$, and define $L=L_X=\alpha_{-u}^{H_X}(P)$ on $X=[1,r]$. Then $\tau(L)=0$, $L^2=I$, and $R=\tau(L^\dagger L)\ge1$ by Hilbert--Schmidt Cauchy--Schwarz. Let $D=L^\dagger L$. In an energy eigenbasis of the full $H$, set
\begin{equation}\label{eq:drift}
 s_{mn}=e^{-\beta(E_m-E_n)/2},\qquad
 K_{mn}=\frac{s_{mn}}{1+s_{mn}}D_{mn},\qquad
 G=\frac{K-K^\dagger}{2i}.
\end{equation}
Directly, $K+K^\dagger=D$ and $\Theta_\beta(K^\dagger)=K$. Thus
\begin{equation}
 \cL(A)=LAL^\dagger-KA-AK^\dagger
\end{equation}
is a GKSL generator with Hermitian coherent part $G$, and its drift is thermally self-dual. The drift construction is an explicit finite-dimensional form of the KMS drift relation studied in Refs.~\cite{Fagnola2010,Ding2025}; the use here is to isolate the truncation error in the jump.

Its reversal difference is exactly $\Phi_L-\Phi_{J_\rho(L)}$, where $\Phi_B(A)=BAB^\dagger$. For any $B,C$,
\begin{equation}\label{eq:oneKraus}
 \norm{\Phi_B-\Phi_C}_\diamond\le(\norm B+\norm C)\norm{B-C}.
\end{equation}
The globally dressed operator $\alpha_{-u}^{H}(P)$ is fixed by $J_\rho$. Hence
\begin{equation}\label{eq:two-tail}
 L-J_\rho(L)=
 [\alpha_{-u}^{H_X}-\alpha_{-u}^{H}](P)
 -\alpha_{-2u}^{H}[\alpha_u^{H_X}-\alpha_u^{H}](P).
\end{equation}
The omitted boundary bond $(r,r+1)$ cannot be reached from the endpoint before $r$ growth events. For the second term, concatenate the commutator words; their total absolute time is $3u$. At total order $n$, the time weights sum to
\[
 \sum_{p+q=n}\frac{(2u)^p u^q}{p!q!}=\frac{(3u)^n}{n!}.
\]
Every surviving difference still contains the omitted bond and therefore at least $r$ growth events. It would be incorrect to apply an extensive operator norm of the outer evolution to an already formed tail. The same support-history count applied to the concatenated words gives, with $z=3\beta J$, $w=e^z-1$, and $F=e^{z+w}$,
\begin{equation}
 \norm{L-J_\rho(L)}\le2F\frac{w^r}{r!},\qquad \norm L,\norm{J_\rho(L)}\le F.
\end{equation}
Equations~\eqref{eq:oneKraus} and \eqref{eq:two-tail} prove $d_\rho(\cL)/R\le4F^2w^r/r!$. If $N=r$, the omitted-bond error is zero. The construction uses a generally nonlocal $G$ and asserts neither $\cL(\rho)=0$ nor a bound on a relaxation rate.

\subsection{Primitivity without an infimum penalty}
Let
\begin{equation}
 \cD_N(A)=\frac1{3N}\sum_{j=1}^N\sum_{P\in\{X,Y,Z\}}(P_jAP_j-A).
\end{equation}
Its canonical strength is one. For every $\gamma>0$, the generator $\cL+\gamma\cD_N$ is primitive. One direct proof begins with the support of any stationary state: invariance under all the added Pauli jumps forces that support to be the whole Hilbert space. For a faithful stationary state, the dissipation identity for a peripheral Heisenberg eigenoperator forces it to commute with all Pauli jumps; it is therefore scalar. Finite-dimensional boundedness excludes a nontrivial Jordan block on the imaginary axis, giving convergence to the unique faithful stationary state. This is consistent with the distinction between invariant-subspace irreducibility and weaker commutant criteria emphasized by Zhang and Barthel \cite{Zhang2024}.

At fixed $N$, the defect is continuous under this perturbation, since
\begin{equation}
 |d_\rho(\cL+\gamma\cD_N)-d_\rho(\cL)|
 \le\gamma\norm{\cD_N-\cD_N^\sharp}_\diamond.
\end{equation}
Meanwhile the strength is $R+\gamma$. Letting $\gamma\downarrow0$ shows equality of the primitive and unrestricted infima in \eqref{eq:E}. It does not show attainment, a uniform spectral gap, or convergence to the target Gibbs state. Combining the attainable bound with \eqref{eq:ising-leak} proves Theorem~\ref{thm:matched}.

\subsection{Periodic cut estimate}
For a cyclic input window of length $r$, cut a bond at padding $h=\lfloor(N-r)/2\rfloor$. Use the same finite forbidden physical rows as in Appendix~\ref{app:spin}. For $h\ge2r$ and $N\ge5r$ these rows fit and remain forbidden for cyclic range-$r$ support. The common-history estimate gives
\begin{equation}\label{eq:ringcut}
 \delta_r(H_N^{\rm per},\beta)\ge B_r^{\rm cof}
 -2^{r/2+1}e^{zr+w}\frac{w^{h+1}}{(h+1)!},\qquad z=2\beta a_+,\quad w=e^z-1.
\end{equation}
The right side is a lower bound through the selected finite row map, not an assumption that Jordan--Wigner boundary conditions on a ring are identical to those on a line. For $r=O(\log N/\log\log N)$, its second term is eventually at most $B_r/2$. Equations~\eqref{eq:ringcut} and \eqref{eq:transfer} justify Corollary~\ref{thm:ringthermal} with the physical-spin support condition retained.

\section{Sharp physical-window repair on rings}\label{app:repair}
\subsection{Range two: singular block elimination and sine cuts}
Partition the canonical coordinates into one-site blocks $H_i$ and exact two-site-support blocks $B_i$ on $\{i,i+1\}$. Range-two coefficient locality allows $B_i$ to couple only to itself and $H_i,H_{i+1}$. Ordering one-site coordinates first gives
\begin{equation}
 C=\begin{pmatrix}A&Z\\Z^*&E\end{pmatrix},\qquad E=\bigoplus_i E_i.
\end{equation}
Positivity implies $\ker E\subset\ker Z$. With the Moore--Penrose inverse,
\begin{equation}\label{eq:singular-Schur}
 C=L+\begin{pmatrix}S&0\\0&0\end{pmatrix},\quad
 L=\begin{pmatrix}ZE^+Z^*&Z\\Z^*&E\end{pmatrix}\succeq0,\quad
 S=A-ZE^+Z^*\succeq0.
\end{equation}
Each block's contribution to $L$ is confined to one actual two-site window. $S$ is a complex positive block-cycle covariance on the $H_i$, and $\Tr L+\Tr S=\Tr C$. This is the standard singular Schur argument, not a strict-positivity assumption.

Write $S=D+O$ with diagonal blocks $D$ and neighboring blocks $O$. For each cut $x$, multiply block $i$ by $f_x(i)=\sin[\pi(i-x\bmod N)/N]$. The cut block vanishes, leaving a positive path covariance. Proposition~\ref{thm:opencone} decomposes it into physical edges. Since
\begin{equation}
 \sum_x f_x(i)^2=N/2,\qquad \sum_x f_x(i)f_x(i+1)=(N/2)\cos(\pi/N),
\end{equation}
normalized averaging gives $S_+=D+cO\in\cK_{N,2}$, $c=\cos(\pi/N)$. On each opened path independently, alternate the signs on its successive surviving blocks. Every surviving edge changes sign, giving $S_-=D-cO\in\cK_{N,2}$ after averaging. This works for both odd and even $N$.

With $b=(1-c)/(2c)$, choose $B=bS_-$. Then
\begin{equation}
 C+B=L+\frac{1+c}{2c}S_+\in\cK_{N,2},\qquad \Tr B\le b\Tr C.
\end{equation}
For an on-site-only correction, $E_0=(\sec(\pi/N)-1)D$ instead gives $C+E_0=L+\sec(\pi/N)S_+$. The cycle witness below proves that both constants are exact for their respective correction classes.

\subsection{Physical-window localization for general range}
Assume $N>2r$, $r\ge2$, and set $m=r-1$, $L=N-r+2$. Each nonidentity coordinate supported in an $r$-window has a unique shortest clockwise containing arc: its complementary empty gap is longer than half the ring. Let $a(P)$ be the first site of that arc. An allowed covariance entry has shortest signed anchor displacement $d$ with $|d|\le m$.

On $\Z/N\Z$ take the zero-extended sine
\begin{equation}\label{eq:sine-filter}
 f(x)=\begin{cases}\sin(\pi x/L),&1\le x\le L-1,\\0,&\text{otherwise},\end{cases}
 \qquad A_f=\sum_x f(x)^2=L/2.
\end{equation}
Let $D_x$ be diagonal on coordinate space with $(D_x)_{PP}=f(a(P)-x)$. Surviving anchors lie between $x+1$ and $x+N-r+1$, and all their physical supports lie in the opened chain from $x+1$ to $x+N$. A covariance edge cannot cross that cut, since the gap between the extreme anchors is $r$ whereas an allowed anchor displacement is at most $r-1$. Thus the surviving support graph is an induced subgraph of the open-chain interval graph. Each $D_xCD_x$ is positive and decomposes on actual windows. Consequently,
\begin{equation}\label{eq:C0}
 C_0=A_f^{-1}\sum_xD_xCD_x\in\cK_{N,r},\qquad \Tr C_0=\Tr C.
\end{equation}
For an allowed pair, $(C_0)_{PQ}=k_d C_{PQ}$ with
\begin{equation}
 k_d=A_f^{-1}\sum_x f(x)f(x-d).
\end{equation}
This step retains physical support, not just a clique condition.

\subsection{Finite Fourier inversion with controlled negative mass}
Let $\theta_j=2\pi j/N$, represented in $[-\pi,\pi]$, and define the even probability law
\begin{equation}\label{eq:nu}
 \nu_j=\frac{|\sum_x f(x)e^{-i\theta_jx}|^2}{NA_f}.
\end{equation}
Then $k_d=\sum_j\nu_je^{id\theta_j}$. Work on real trigonometric polynomials of degree at most $m$ with sampled norm $\norm p_g=\max_j|p(\theta_j)|$. Taylor expansion at a point of maximum absolute value, together with the classical Bernstein inequality $\norm{p''}_\infty\le m^2\norm p_\infty$, gives
\begin{equation}\label{eq:sample-norm}
 \norm p_g\ge s_0\norm p_\infty,\qquad s_0=1-\frac{\pi^2m^2}{2N^2}.
\end{equation}
The maximum is within $\pi/N$ of a grid point and the first derivative vanishes there. No matrix-valued extension theorem is used.

Let $T$ be convolution with $\nu$. For even $N$, split the weight at $\pi$ equally between $\pi$ and $-\pi$ by periodicity. Symmetry cancels the linear Taylor terms, giving
\begin{equation}\label{eq:Tnorm}
 \norm{(I-T)p}_g\le\frac{m^2}{2s_0}\left(\sum_j\nu_j\theta_j^2\right)\norm p_g.
\end{equation}
Write $\phi=\pi/L$, $e=1-\cos\phi$, and $q_j=1-\cos\theta_j$. Parseval applied to the cyclic discrete Laplacian $\Delta f=2f-T_1f-T_{-1}f$ gives
\begin{equation}\label{eq:two-moments}
 \sum_j\nu_jq_j=e,\qquad
 \sum_j\nu_jq_j^2=v=e^2+\kappa\frac{\sin^2\phi}{L},\qquad
 \kappa=\begin{cases}2,&r=2,\\1,&r\ge3.\end{cases}
\end{equation}
At nonzero nodes, $\Delta f=2ef$. If $L<N$, each of the two distinct zero endpoints contributes $\sin^2\phi$ to $\norm{\Delta f}_2^2$. When $r=2$, the endpoints coincide at a single cyclic node with value $-2\sin\phi$, doubling that contribution. This boundary factor is needed even though it does not change the leading asymptotic coefficient.

For $|\theta|\le\pi$, Taylor's inequality and $\theta^2\le(\pi^2/2)(1-\cos\theta)$ imply
\begin{equation}
 \theta^2\le2(1-\cos\theta)+\frac{\pi^4}{48}(1-\cos\theta)^2.
\end{equation}
It follows from \eqref{eq:Tnorm} that $\norm{I-T}\le a_*$, where
\begin{equation}\label{eq:astar}
 a_* =\frac{m^2}{s_0}\left(e+\frac{\pi^4}{96}v\right).
\end{equation}
When $s_0>0$ and $a_*<1$, Neumann inversion gives $\norm{T^{-1}}\le(1-a_*)^{-1}$. The real functional $p\mapsto(T^{-1}p)(0)$ extends from the sampled polynomial subspace to $\R^N$ by finite-dimensional Hahn--Banach with the same norm. Therefore there are real weights $\mu_j$ such that
\begin{equation}\label{eq:mu}
 \sum_j\mu_j=1,\qquad \sum_j\mu_je^{id\theta_j}=\frac1{k_d}\quad(|d|\le m),\qquad
 \sum_j|\mu_j|\le\frac1{1-a_*}.
\end{equation}
The real cosine and sine identities give the displayed complex moment equality.

Let $U_j$ be diagonal on coordinate space with entries $e^{i\theta_ja(P)}$. These diagonal phase operations preserve coordinate supports; they are not asserted to be physical unitary dynamics. Each phase conjugate $U_jC_0U_j^*$ stays in $\cK_{N,r}$ and has the same trace. Equations~\eqref{eq:C0} and \eqref{eq:mu} imply
\begin{equation}
 C=\sum_j\mu_jU_jC_0U_j^*=A_+-B,
\end{equation}
where $A_+$ and $B$ are the sums with positive and negative weights, respectively. Thus both $B$ and $C+B=A_+$ are locally decomposable, and
\begin{equation}\label{eq:etaexplicit}
 \frac{\Tr B}{\Tr C}\le\frac{a_*}{2(1-a_*)}.
\end{equation}
The phases in \eqref{eq:mu} are exact $N$th roots. Arbitrary continuous phases would not identify two anchor differences that differ by $N$, and would not justify the seam step.

For a convenient less sharp finite bound, using only the first moment and $\theta^2\le(\pi^2/2)q$ gives $\norm{I-T}\le\alpha=\pi^2m^2e/(4s_0)$. For $N\ge8r$, $s_0\ge1-\pi^2/128$ and $L\ge7N/8$; substitution in $\alpha/[2(1-\alpha)]$ gives the stated bound $13m^2/N^2$.

\subsection{Matching lower bound on every size sequence}
Put $M=\lceil N/m\rceil$ and choose active physical sites $0,m,\ldots,(M-1)m$. If $N>3m$, their cyclic gaps are $m,\ldots,m,t$, with $1\le t\le m$, $M\ge4$, and every sum of two consecutive gaps exceeds $m$. Every length-$(m+1)$ window therefore contains at most two active sites; if two occur, they are consecutive. Conversely, each consecutive pair fits in an allowed window. Compressing the physical cone to one traceless coordinate at each active site gives exactly the edge-PSD cone of an $M$-cycle.

Use the classical signed-cycle obstruction described in Section~9.2 of Ref.~\cite{Vandenberghe2015}. Let $U$ be a unitary signed cyclic shift with total twist $(-1)^{M+1}$, set $A=U+U^*$, and put $a=[2\cos(\pi/M)]^{-1}$. The eigenphases give $\lambda_{\min}(A)=-2\cos(\pi/M)$, so $C=I+aA\succeq0$. Extend it by zero on unused coordinates. The witness $W=I-A$ on active coordinates, extended by \emph{identity} on unused coordinates, satisfies $0\preceq W_X\preceq2I_X$ on every physical window. Hence every repair obeys
\begin{equation}
 0\le\Tr W(C+B)\le M(1-2a)+2\Tr B,
 \qquad \frac{\Tr B}{\Tr C}\ge a-\frac12.
\end{equation}
Opposite-phase edge additions attain the scalar lower cost: $B=(a-1/2)(I-A/2)$ and $C+B=(a+1/2)(I+A/2)$ are both edge-PSD sums. The full witness controls all unused coordinates, so allowing auxiliary directions cannot reduce the bound. For on-site-only repair its expectation on the correction is exactly its trace, forcing cost $2a-1$; uniform diagonal loading attains that value.

We have proved, for every $N>3m$,
\begin{equation}\label{eq:lowerallN}
 h_{N,r}\ge\frac{\sec(\pi/\lceil N/m\rceil)-1}{2}.
\end{equation}
At $r=2$, this matches the preceding upper bound and proves \eqref{eq:r2cost}. For $r/N\to0$, \eqref{eq:two-moments} gives $v/e=O(1/N)$, while $e=\pi^2[1+O(r/N)]/(2N^2)$ and $s_0=1-O(m^2/N^2)$. Thus \eqref{eq:etaexplicit} is $[\pi^2/4+O(r/N)]m^2/N^2$. Since $M=N/m+O(1)$, \eqref{eq:lowerallN} has the same leading term. This proves Theorem~\ref{thm:repair}.

\subsection{What trace control does imply}
If $b=\Tr B/R$, positivity gives
\begin{equation}
 \norm{\frac{C+B}{R+\Tr B}-\frac CR}_1\le\frac{2b}{1+b}.
\end{equation}
For qubit range-$r$ local corrections, the general norm bound $\norm{\cD_B}_\diamond\le2^{r+1}\Tr B$ follows from $\norm L^2\le2^r\norm L_{2,\HS}^2$ for each local jump. It is dimension dependent and is not an equivalence between the trace and generator objectives. The exact operational calculation below is needed to say more for the signed-cycle family.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figures/range_two_repair.pdf}
\caption{Exact worst-case positive range-two repair cost $(\sec(\pi/N)-1)/2$ and its large-$N$ leading term. The curves evaluate Theorem~\ref{thm:repair}; no numerical cone optimization is used.}\label{fig:range2}
\end{figure}

\section{Exact window cost, rigidity, and diamond norm}\label{app:window}
\subsection{Full-cone dual certificate}
For $2\le\ell\le\lceil N/2\rceil$, one has $2(\ell-1)<N$. Consequently, on any physical $\ell$-window the selected-coordinate compression of \eqref{eq:Well} is exactly $P_X=v_Xv_X^*/\ell$, with the seam-adjusted signs of $V$, and its auxiliary-coordinate compression is zero. The nonzero differences of two coordinates in that window have unique representatives among $-(\ell-1),\ldots,\ell-1$. Thus $0\preceq W_{\ell,X}\preceq I_X$ for every window, including smaller windows after padding. Directly,
\begin{equation}
 \Tr(W_\ell C_a)=\frac N\ell-\frac{2aN}\ell=-\frac{N\eps}\ell.
\end{equation}
For any feasible $B$, local positivity gives
\begin{equation}
 0\le\Tr W_\ell(C_a+B)\le-\frac{N\eps}\ell+\Tr B.
\end{equation}
This proves the lower bound in the full physical coordinate cone. The zero extension here differs from the identity extension used for \eqref{eq:lowerallN}; the two witnesses serve different normalization and rigidity purposes.

\subsection{An explicit local positive factorization}
The columns of $D_\ell(V)$ are physical flat windows, so $B_*$ in \eqref{eq:Bstar} belongs to $\cK_{N,\ell}$ and has trace $N\eps/\ell$. Put
\begin{equation}\label{eq:hLaurent}
 h=2a-\frac{\eps(\ell^2-1)}6.
\end{equation}
The following exact identity supplies a factorization of the corrected covariance:
\begin{align}\label{eq:positive-Laurent}
 C_a+B_*={}&\frac h2(I-V)(I-V)^*\\
 &+\frac{\eps}{\ell^2}\sum_{t=1}^{\ell-2}\binom{\ell-t+1}{3}
 [(I-V)(I-V^t)]\,[(I-V)(I-V^t)]^*.\nonumber
\end{align}
A column of $(I-V)(I-V^t)$ lies in at most $t+2\le\ell$ consecutive sites; repeated coordinates at $t=1$ cause no difficulty. Every coefficient is nonnegative. Indeed, the positivity range in \eqref{eq:Ca} gives
\begin{equation}
 \frac\eps{1+\eps}\le1-\cos(\pi/N),\qquad
 h=(1+\eps)\left[1-\frac\eps{1+\eps}\frac{\ell^2-1}{6}\right]>0.
\end{equation}
For example, $1-\cos(\pi/N)\le\pi^2/(2N^2)$ and $\ell\le N$ already bound the bracket below by $1-\pi^2/12>0$.

To verify \eqref{eq:positive-Laurent}, first work with a unit-circle scalar $z$. The identities
\begin{align}
 1-\frac{|D_\ell(z)|^2}{\ell^2}
 &=\frac2{\ell^2}\sum_{d=1}^{\ell-1}(\ell-d)(1-\cos d\theta),\qquad z=e^{i\theta},\\
 d^2-|D_d(z)|^2&=\sum_{0\le k<j<d}|z^k-z^j|^2
\end{align}
separate a multiple of $|1-z|^2$ from positive products $|1-z|^2|1-z^t|^2$. Their coefficients are determined by
\begin{equation}
 \sum_{d=t+1}^{\ell-1}(\ell-d)(d-t)=\binom{\ell-t+1}{3},\qquad
 \sum_{d=1}^{\ell-1}(\ell-d)d^2=\frac{\ell^2(\ell^2-1)}{12}.
\end{equation}
This is a Laurent-polynomial identity, hence remains exact upon substituting the unitary $V$. The resulting physical factorization proves attainment and the positive-cost part of Theorem~\ref{thm:window}. The general sum-of-squares and Fourier context is provided by Refs.~\cite{Fawzi2016,Fawzi2017}; the displayed identity and physical supports are what is used here.

\subsection{Zero cost at the fan threshold}
Triangulate the cycle by the fan with triangles $\{0,i,i+1\}$, $1\le i\le N-2$. The shortest cyclic interval containing such a triangle has length
\begin{equation}
 N-\max\{i,N-i-1\}+1\le\lceil N/2\rceil+1.
\end{equation}
The fan is chordal. Since $C_a$ is positive and sparse on its subgraph, the same singular-safe Schur elimination as in Proposition~\ref{thm:opencone} decomposes it into positive triangle pieces. Each piece now fits in an allowed physical window. This proves zero cost for all larger $\ell$.

For this family, eliminating vertices $1,\ldots,N-2$ can also be done directly: every proper path pivot is positive, since the least eigenvalue of the eliminated principal path block on vertices $1,\ldots,N-2$ is
\begin{equation}
 1-2a\cos(\pi/(N-1))>0
\end{equation}
throughout the parameter interval, including the singular cycle endpoint. The final two-coordinate block remains positive semidefinite. For $\ell=1$ no diagonal correction can remove the nonzero cycle off-diagonals, proving infeasibility. When $0\le a\le1/2$, assigning diagonal weight $a$ to each end of each signed edge gives positive edge pieces, with residual diagonal $1-2a$.

The eigenvalues of $V$ are $e^{i(2j+1)\pi/N}$. They prove the PSD interval and endpoint rank in \eqref{eq:Ca}. The rational choice $a=1/2+1/N^2$ is strictly admissible because $\cos(\pi/N)\le1-2/N^2$ and $(1+2/N^2)(1-2/N^2)<1$.

\subsection{Exact slack and averaging}
For factorizations \eqref{eq:factBA}, compute
\begin{align}
 \Tr B-\frac{N\eps}\ell
 &=\Tr[(I-W_\ell)B]+\Tr[W_\ell(C_a+B)]\\
 &=\sum_j\norm{(I-P_{X_j})b_j}^2+\sum_k\norm{P_{Y_k}a_k}^2.
\end{align}
The last equality uses that each local compression is a projection. This proves \eqref{eq:slack}, including the absence of auxiliary directions in an optimal correction. Every optimum can therefore be written
\begin{equation}\label{eq:flatweights}
 B=\sum_{j=0}^{N-1}w_jv_jv_j^{\mathsf T},\qquad w_j\ge0,\qquad
 \sum_jw_j=\frac{N\eps}{\ell^2},
\end{equation}
where $v_j=D_\ell(V)e_j$ is real. Global complex phases of individual factor columns have no effect on their outer products. Conjugation by $V$ cycles these projectors, and averaging all $N$ conjugates replaces each weight by $\eps/\ell^2$, yielding $B_*$. If $B$ itself satisfies $VBV^*=B$, it equals that average and hence equals $B_*$. This establishes uniqueness only within the $V$-invariant class. Equation~\eqref{eq:flatweights} is a necessary form, not a sufficiency test for $C_a+B\in\cK_{N,\ell}$.

\subsection{The operational norm and kink configurations}
For real $B\succeq0$, choose a real factorization $B=\sum_b b b^{\mathsf T}$. The jumps $L_b=\sum_jb_jX_j$ are commuting and Hermitian. Put $T=\sum_bL_b^2$ and $\Phi(A)=\sum_bL_bAL_b$. The norm identity for completely positive maps gives $\norm\Phi_\diamond=\norm{\Phi^*(I)}=\norm T$ \cite{Watrous2018}; the anticommutator part has diamond norm at most $\norm T$. In a simultaneous eigenbasis of the $X_j$,
\begin{equation}
 \norm T=\max_{x\in\{\pm1\}^N}x^{\mathsf T}Bx.
\end{equation}
For a maximizing $x$, take $\ket{\psi_\pm}=(\ket x\pm\ket{-x})/\sqrt2$. Each $L_b$ sends $\ket{\psi_+}$ to $(b\cdot x)\ket{\psi_-}$, while $T$ has the same eigenvalue $t_x=x^{\mathsf T}Bx$ on both vectors. Therefore
\begin{equation}
 \cD_B(\ket{\psi_+}\bra{\psi_+})
 =t_x(\ket{\psi_-}\bra{\psi_-}-\ket{\psi_+}\bra{\psi_+}),
\end{equation}
whose trace norm is $2t_x$. This proves Proposition~\ref{thm:normidentity}.

For an optimal covariance \eqref{eq:flatweights}, the inequality $|v_j\cdot x|\le\ell$ gives $x^{\mathsf T}Bx\le N\eps$. For the reverse estimate, average over $x^{(k)}=V^k\mathbf1$, $0\le k<N$, where $\mathbf1$ is the all-ones sign vector. For a fixed $v_j$, the noncrossing positions contribute $(N-\ell+1)\ell^2$ and the crossing positions contribute $\sum_{t=1}^{\ell-1}(\ell-2t)^2$. Hence
\begin{equation}\label{eq:kink}
 \frac1N\sum_{k=0}^{N-1}|v_j\cdot x^{(k)}|^2
 =\ell^2-\frac{2\ell(\ell^2-1)}{3N}.
\end{equation}
Multiplying by the weights in \eqref{eq:flatweights} and using maximum at least average proves \eqref{eq:operational}. The lower bound applies to every trace optimum, including nonuniform ones, and requires no uniqueness assumption.

\section{Qualified interacting extensions}\label{app:interacting}
These results use the finite physical rows of Appendix~\ref{app:spin}, keeping the fixed-range and parameter quantifiers explicit.

\subsection{A finite row map with a thermodynamic limit}
Anchor an input interval at $X=\{1,\ldots,r\}$ and use local Jordan--Wigner coordinates $d_1,\ldots,d_{6r-2}$ on $W=\{1,\ldots,3r-1\}$. Let $B=\{1,\ldots,2r\}$ and $E=\{4r-1,\ldots,6r-2\}$. Take every nonempty $d_S$, $S\subset B$, as an input column and retain output rows
\begin{equation}\label{eq:finite-rows}
 d_Ud_y,\qquad U\subset B,\quad |U|\le2r-1,\quad y\in E.
\end{equation}
There are $4^r-1$ columns and $2r(4^r-1)$ orthonormal rows, up to unit phases. For odd $|U|$, physical endpoints lie in $X$ and the distant block. For even $|U|$, the string on $X$ is full parity times $d_U$, not the identity since $U\ne B$. These rows are forbidden at interval range $r$, and at cyclic range $r$ when $N\ge4r-2$.

These are the prefix-cancelled physical rows of Appendix~\ref{app:spin}. Estimate \eqref{eq:That} gives a limiting matrix $M_r(\beta,\theta)$ as padding grows, uniformly on compact complex-parameter sets. Its entries are tracial Pauli coefficients, not Gibbs expectations.

\subsection{Explicit fixed-range perturbation radii}
Let $H_{\epsilon,N}=H_{0,N}+\epsilon V_N$, with $H_{0,N}$ the positive free chain and arbitrary on-site/bond terms of $V_N$ of norm at most one. They need not preserve quadratic fermionic structure. For a complex parameter radius $R_0>0$, set
\begin{equation}
 C_r(R_0)=2^{r/2}\widehat F_r(\beta/2,a_++R_0),\qquad B=B_r^{\rm cof}.
\end{equation}
Cauchy's estimate gives, for $|\epsilon|<R_0$,
\begin{equation}\label{eq:perturb}
 \norm{\Theta_{H_\epsilon}-\Theta_{H_0}}_{\cA_X^0,\,2,\HS\to2,\HS}
 \le C_r(R_0)\frac{|\epsilon|/R_0}{1-|\epsilon|/R_0}.
\end{equation}
Accordingly, on open chains with $N\ge5r-3$,
\begin{equation}\label{eq:openradius}
 |\epsilon|\le\frac{R_0B}{2C_r(R_0)+B}
 \quad\Longrightarrow\quad \delta_r(H_{\epsilon,N},\beta)\ge B/2.
\end{equation}
For a ring, choose $h\ge2r$ so that $2^{r/2+1}\widehat T_{r,h}(\beta/2,a_+)\le B/4$ and take $N\ge r+2h$. The unperturbed finite row map then has singular minimum at least $3B/4$. Thus
\begin{equation}\label{eq:ringradius}
 |\epsilon|\le\frac{R_0B}{4C_r(R_0)+B}
 \quad\Longrightarrow\quad \delta_r(H_{\epsilon,N}^{\rm per},\beta)\ge B/2.
\end{equation}
These bounds are uniform in volume and disorder at fixed $r$, not in range: the radii shrink with $r$.

\subsection{Generic periodic interactions and a non-generic open question}
Let $\theta\in\R^{12}$ specify three one-site Pauli coefficients and nine nearest-neighbor two-site Pauli coefficients of a translation-invariant periodic qubit chain. At fixed $\beta>0$, the finite-row Gram determinant
\begin{equation}\label{eq:analytic-Gram}
 g_r(\beta,\theta)=\det[M_r(\beta,\theta)^*M_r(\beta,\theta)]
\end{equation}
is nonnegative and real analytic. At the positive uniform transverse-Ising point, $g_r>0$ for every $r$ by the finite-row bound. Thus its zero set is a proper real-analytic set, of measure zero and with empty interior. Taking the complement of the countable union over $r$ produces a full-measure residual set $\mathcal G_\beta$.

For each $\theta\in\mathcal G_\beta$ and each finite $r$, uniform finite-size convergence of the row map gives numbers $c_r(\beta,\theta)>0$ and $N_r(\beta,\theta)<\infty$ such that
\begin{equation}\label{eq:generic}
 \delta_r(H_{\theta,N}^{\rm per},\beta)\ge c_r(\beta,\theta)
 \quad\text{for all }N\ge N_r(\beta,\theta).
\end{equation}
Translation invariance covers every cyclic interval, with range-dependent constants and thresholds. No boundary-uniform generic open-chain theorem is inferred. Combining \eqref{eq:generic} with vanishing fixed-range repair cost excludes nonzero exactly reversible coefficient-local noise on sufficiently large rings.

The one-parameter consequences are deferred. Neither genericity nor finite-range, high-temperature evidence proves an all-range, all-temperature statement at a prescribed nongeneric parameter point; the deferred-findings note describes the specific mixed-field question.

\section{Scope of formal and computational evidence}\label{app:evidence}
The supplied formal evidence is partial. The archived Lean sources and replay receipts report successful compilation of 19 units, containing 249 distinct theorem declarations and seven separate definition audits, with Lean~4.34.1 and the pinned mathlib revision. These counts describe declarations, not independent physical conclusions or a percentage of this paper verified. The saved axiom audits report only the standard logical axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The manuscript package also records a source-manifest check.

The relevant formal interfaces are finite-dimensional. They establish projected-Choi algebra with unnormalized vectorization; the antilinear covariance transformation and additive tail functional; positive patch-sum closure and signed reconstruction; short-gap cycle geometry; and conditional finite witness inequalities. Separate archived results concern population-active noise and rate allocation, including ring quadratic and four-site tie identities. The quoted thermal infimum uses total canonical strength $R$. The physical identifications and analytic inputs remain hypotheses where the interface requires them.

In particular, the formal material does \emph{not} establish the full physical-spin Gibbs leakage theorem, the uniform cofactor and complex-time estimates, the primitive optimization statement, the physical Schur and Fourier localization joins, the sharp $\pi^2/4$ asymptotic, or the periodic thermal consequence. The variable-window cost, fan construction, optimizer rigidity, and operational norm results in Section~\ref{sec:window} are later analytic results and have no new Lean certification. The normalized Choi-to-diamond step in Proposition~\ref{thm:choi} and the zero-defect stationarity statement in Section~\ref{sec:framework} are also analytic here.

The original verification package includes sources, dependency pins, a theorem ledger, saved compiler and axiom-audit logs, and replay instructions, but no compiled object files. The package documents the provenance and scope of the saved checks. No clean-machine replay, additional kernel certification, or continuing proof campaign is claimed here.

The archived finite-check script includes exact-arithmetic checks that reproduce selected Laurent identities, window witnesses, and sign-configuration formulas. They are diagnostics of stated finite cases, not evidence that substitutes for the general analytic proofs. The main arguments do not depend on fitted curves or numerical optimization.

The package indexes the consulted literature and records the source of the analytic exact-zero stationarity result.

\subsection*{Research method and contributions}
Mark Gladden conceived and directed the AbPh research program at EQP AI, developed its automated research workflow and controls, and supervised derivation, review, formalization, and manuscript preparation. AI models contributed substantively to hypothesis generation, derivations, proof drafts, code, literature comparisons, criticism, and writing. This account does not imply that the named human author personally carried out every derivation.

The research used repeated AI-assisted criticism and blind-review stages. These were internal research controls. The workflow used scenario prompts to generate hypotheses, with the scientific evidence supplied by the proofs and checks reported here.

\clearpage
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}